\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx}
\usepackage[margin=0.86in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\point}[1]{[#1]}
\title{Reconstructing three-point supports from their ordered convolution squares}
\author{Alexandre Couret}
\date{19 November 2026}

\begin{document}
\maketitle
\begin{abstract}
Given two three-element subsets of an abelian group, we classify when their
labelled ordered sum counts agree, with diagonal pairs included. Equality
comes either from a translation by an element killed by doubling or from
an explicit exceptional configuration involving both doubling and tripling.
We give a proof using parity and the doubling fibres, and identify the
corresponding Lean theorem registered in Palomar.
\end{abstract}

\begin{center}
\begin{tabularx}{\textwidth}{@{}lXp{0.35\textwidth}@{}}
\toprule
Symbol & Definition or domain & Role \\
\midrule
$G,S,T$ & $G$ abelian, $S,T\subseteq G$, $|S|=|T|=3$ & Ambient additive group and the two supports. \\
$R_S(z)$ & $\#\{(x,y)\in S\times S:x+y=z\}$ & Ordered coefficient at the group element $z\in G$. \\
$H,Q,\pi$ & $H=\{u\in G:2u=0\}$, $Q=G/H$, $\pi:G\to Q$ & Kernel of doubling, quotient and quotient map. \\
$S+u$ & $\{s+u:s\in S\}$ & Translation by $u\in G$. \\
$\point{z}$ & $\point{z}(w)=\mathbf 1_{w=z}$ & Point mass at $z$, used to expand the coefficient function. \\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Reconstruction from sums.}
The observation records nine sums with multiplicity at their original labels
in $G$. A translation by $u\in H$ preserves every label because each sum
shifts by $2u$. The question is whether these translations exhaust the
ambiguity. Classical fixed-order reconstruction \cite{selfridge-straus}
uses distinct summands, and subset-sum reconstruction \cite{glaudo-kravitz}
uses sums of all subset sizes. Here the diagonal terms are part of the
observation and their parity drives the proof.

\begin{theorem}\label{thm:classification}
Let $G$ be any abelian group and let $S,T\subseteq G$ each have exactly
three elements. Then $R_S(z)=R_T(z)$ for every $z\in G$ if and only if
at least one of the following holds.
\begin{enumerate}
\item There is $u\in H$ with $T=S+u$.
\item There are $a,b,d,u\in G$ with $d\in H\setminus\{0\}$,
$u\in H$, $2a\ne2b$ and $3(b-a)\in\{0,d\}$, such that
\[
 S=\{a,b,b+d\},\qquad T=\{a,2b-a,2b-a+d\}+u.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Modulo two, every off-diagonal pair cancels with its reverse. Hence
$R_S\equiv\sum_{s\in S}\point{2s}\pmod 2$. The fibres of doubling are
cosets of $H$. Three points occupy those cosets with multiplicity pattern
$(1,1,1)$, $(3)$ or $(1,2)$. The first pattern has three odd coefficients,
whereas each other pattern has one. In pattern $(3)$ all sums belong to a
single coset of $H$. In pattern $(1,2)$ write the support as $\{a,b,b+d\}$
with $d\in H\setminus\{0\}$ and $x=\pi(a)\ne y=\pi(b)$.
The sums $2b$ and $a+b$ occur and have distinct quotient labels $2y$ and
$x+y$. Thus equal squares have the same pattern.

In patterns $(1,1,1)$ and $(3)$ the parity data and the pattern determine
the full multiset of diagonal terms. Subtract them and divide by two to
recover the three off-diagonal unordered pair sums. These sums are
distinct by cancellation. Any bijection between the three edges of two
triangles is induced by matching the vertices opposite those edges.
Relabel the vertices $s_i,t_i$ accordingly. Writing $u_i=t_i-s_i$ gives
$u_i+u_j=0$ for every $i\ne j$, which forces $u_1=u_2=u_3\in H$.

For pattern $(1,2)$, the expansion is
\[
 R_S=\point{2a}+2(\point{2b}+\point{2b+d}
                         +\point{a+b}+\point{a+b+d}).
\]
If $R_T=R_S$, its singleton has double $2a$, so write
$T=\{a+u,c,c+e\}$ with $u\in H$ and $e\in H\setminus\{0\}$.
Set $z=\pi(c)\ne x$. Removing the singleton coefficient leaves two
pairs of distinct labels in distinct cosets for each support.
Their matching is either direct or crossed.

In a direct matching $x+z=x+y$, hence $z=y$.
Matching the actual pairs in this coset gives
$\{a+u+c,a+u+c+e\}=\{a+b,a+b+d\}$. The difference of the two
points is $d$ up to sign, and $-d=d$, so $e=d$. Subtracting $a+u$
now gives $\{c,c+e\}=\{b+u,b+d+u\}$, since $-u=u$.

In a crossed matching $x+z=2y$ and $2z=x+y$.
Matching the actual pair in coset $2y$ gives $e=d$ and
$\{c,c+e\}=\{2b-a+u,2b-a+d+u\}$ by the same subtraction.
The other pair in $R_T$ is $\{4b-2a,4b-2a+d\}$. It equals
$\{a+b,a+b+d\}$ precisely when $3(b-a)\in\{0,d\}$.

Conversely a translation by $H$ preserves each ordered coefficient.
In the exceptional case, first take $u=0$. The singleton term is unchanged
and the pair of mixed sums for $T$ is $\{2b,2b+d\}$. The other pair is
$\{4b-2a,4b-2a+d\}$, which equals $\{a+b,a+b+d\}$ by the tripling
condition. The expansions agree. Translating by $u\in H$ completes the proof.
\end{proof}

\paragraph{A six-element example.}
In $G=\mathbb Z/6\mathbb Z$, take $S=\{0,1,4\}$ and $T=\{0,2,5\}$.
Here $a=0$, $b=1$, $d=3$ and $3(b-a)=d$. In the order of residues
$0,1,2,3,4,5$ both coefficient vectors are $(1,2,2,0,2,2)$.
Modulo $H=\{0,3\}$ their singleton coset is the same and their double
cosets differ. Any ambient translation between the supports would fix
the singleton coset and therefore every coset, which is impossible.

\paragraph{Relation to the cyclic literature.}
Yang and Tang \cite{yang-tang} study this same ordered coefficient
function on cyclic groups under restrictions on the size of the symmetric
difference. The example above is covered by Chen and Yan
\cite[Theorem 1.2(ii)]{chen-yan}: the union omits $3$, the intersection is
$\{0\}$, and the other two antipodal pairs are split between the supports.

In fact, this cyclic example represents every exceptional configuration in
Theorem~\ref{thm:classification}. Set $v=b-a$ and take $g=v$ if $3v=d$,
or $g=v+d$ if $3v=0$. In either case $3g=d$ and $2g=2v\ne0$, so $g$
has order six. Subtracting $a$ from $S$ and $a+u$ from $T$ gives
$\{0,g,4g\}$ and $\{0,2g,5g\}$, respectively. Thus the exceptional
forms are embeddings of the same cyclic pattern, with the translations
specified in the theorem. The classification also proves necessity for
arbitrary abelian ambient groups. This comparison leaves the full
bibliographic comparison and priority assessment open.

\subsection*{Formal statement and provenance}
Theorem~\ref{thm:classification} corresponds to
\texttt{Couret.Palomar.classification} in the Palomar record
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-08-000010\&version=1}{PALOMAR-2026-11-08-000010 v1}.
The formal statement uses finite sets with decidable equality and has no
finiteness hypothesis on the ambient group. The
\href{https://github.com/alexcour/couret-finite-verifications/blob/24f69d5c2635ff405a628c170086a62d477fd3a5/Challenge.lean}{immutable Lean statement}
can be read alongside the proof above. This exposition adapts the earlier
public STROBO-2TORS written argument \cite{couret-written}. ChatGPT Codex
drafted the exposition from that argument and the registered Lean source.
Independent human mathematical review and a full priority assessment
remain open.

\end{document}